\documentclass[11pt]{article}
\usepackage{libertine}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[margin=1in]{geometry}
\usepackage[colorlinks=false]{hyperref}
\usepackage{microtype}
\hypersetup{
  pdftitle={Refutation of the 5.035d stable-column threshold for integer tetrahedra},
  pdfauthor={Responsible person: Yufeng Liu}
}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\R}{\mathbb{R}}

\newcommand{\N}{\mathbb{N}}

\title{Refutation of the $5.035\,d$ stable-column threshold\\for integer tetrahedra}
\author{Responsible person: Yufeng Liu\\Hokkaido University\\ORCID 0009-0006-8032-7848\\{\small(Primarily AI-generated text; no human author claimed)}}
\date{Version 2, 29 December 2026}

\begin{document}
\maketitle

\begin{abstract}
In their study of integer tetrahedra up to congruence, East, Hendriksen, and Park observed that the count $t_{6d-k}^d$ of integer tetrahedra of diameter $d$ and perimeter $n = 6d - k$ stabilizes to a biquadratic quasi-polynomial $a_k = (k^4 + 42k^2 + b_k)/96$ once $n$ is close to $6d$, and empirically located the stabilization boundary at $\lceil 5.035\,d \rceil$. In the DeepMind Formal Papers repository this is formulated as \path{Papers.arxiv_2112_00899.ConjStableColumn}: $t_{6d-k}^d = a_k$ whenever $d \ge 1$ and $\lceil 5.035\,d \rceil < 6d - k$. We refute this conjecture and show that the true linear stabilization threshold cannot be smaller than $c^* = 4 + \sqrt{6} - \sqrt{2} \approx 5.03527618 > 5.035$. Specifically, the edge-labelled $K_4$ graph with four edges equal to $d$ and two adjacent edges equal to $m$ ($1 \le m \le d$) fails the Cayley--Menger realizability condition~(T6) whenever $4d^2m^2 \le m^4 + d^4$, causing its $S_4$-orbit to be missed among the $a_{2(d-m)}$ zero-containing deficit orbits and yielding $t_{4d+2m}^d < a_{2(d-m)}$. Taking $d = 3657$, $m = 1893$, $k = 3528$ gives $6d - k = 18414 > 18413 = \lceil 5.035 \cdot 3657 \rceil$ with $t_{18414}^{3657} < a_{3528}$. Moreover, for every $c < c^*$ there are arbitrarily large diameters $d$ and deficits $k$ with $cd < 6d - k$ and $t_{6d-k}^d < a_k$. The complete refutation and asymptotic lower bound are formally verified in Lean~4.
\end{abstract}

\section{Introduction}
Let $t_n^d$ denote the number of congruence classes of non-degenerate Euclidean tetrahedra whose six edge lengths are positive integers with sum (perimeter) $n$ and maximum (diameter) $d$. In their enumeration of integer tetrahedra, East, Hendriksen, and Park~\cite{ehp} discovered that the bottom of each diameter-$d$ column stabilizes: for small deficit $k = 6d - n$, the count $t_{6d-k}^d$ becomes independent of $d$ and equals the \emph{Stable Column Sequence}
\begin{equation}\label{eq:ak}
  a_k = \frac{k^4 + 42k^2 + b_k}{96},
\end{equation}
where $b_0 = 96$ and for $k \ge 1$ the offset $b_k$ is periodic modulo $12$ with values $b_k = 192$ ($k \equiv 0$), $53$ ($k \equiv 1, 5, 7, 11$), $104$ ($k \equiv 2, 10$), $117$ ($k \equiv 3, 9$), $128$ ($k \equiv 4, 8$), and $168$ ($k \equiv 6$). Based on computations up to $d = 200$, East, Hendriksen, and Park~\cite[Section~4.4]{ehp} remarked that the last unstable entry in column $d$ appears to occur at $\lceil 5.035\,d \rceil$, and posed Conjecture~4.13 asserting that $t_{6d-k}^d = a_k$ for suitably small $k$. In the DeepMind Formal Papers formalization of~\cite{ehp}~\cite{fp2021}, this stabilization claim is encoded as \path{Papers.arxiv_2112_00899.ConjStableColumn}:
\[
  \forall\, d, k \in \N,\quad 1 \le d \; \wedge \; \lceil 5.035\,d \rceil < 6d - k \implies t_{6d-k}^d = a_k.
\]
(The upstream formalization~\cite{fp2021} already proves unconditional stabilization for $2k \le d$, i.e., $n \ge 5.5\,d$, and verifies that $(d,k) = (29, 28)$, where $n = 146 < 147 = \lceil 5.035 \cdot 29 \rceil$, is unstable.)

The purpose of this note is to show that the empirical constant $5.035$ falls slightly short of the geometric obstruction constant
\[
  c^* := 4 + \sqrt{6} - \sqrt{2} \approx 5.0352761804,
\]
so that \path{ConjStableColumn} fails for sufficiently large $d$, and in fact no threshold strictly below $c^*$ can guarantee stabilization.

\begin{theorem}[Obstruction family and refutation]\label{thm:refute}
Let $d, m \in \N$ satisfy $1 \le m \le d$ and
\begin{equation}\label{eq:quartic}
  4d^2 m^2 \le m^4 + d^4.
\end{equation}
Setting $k = 2(d - m)$, we have $t_{6d-k}^d < a_k$. In particular, for $(d, m, k) = (3657, 1893, 3528)$ we have $6d - k = 18414 > 18413 = \lceil 5.035 \cdot 3657 \rceil$ and $t_{18414}^{3657} < a_{3528}$, refuting \path{Papers.arxiv_2112_00899.ConjStableColumn}.
\end{theorem}

\begin{theorem}[Asymptotic lower bound $c^*$]\label{thm:lower}
For every real number $c < 4 + \sqrt{6} - \sqrt{2}$ and every $N \in \N$, there exist integers $d \ge N$ and $k \ge 0$ such that $c\,d < 6d - k$ and $t_{6d-k}^d < a_k$.
\end{theorem}

\begin{remark}[Geometric origin of $c^*$ and sharpness]
Consider an equilateral triangle of side $1$ in $\R^2$ together with a fourth coplanar point on the perpendicular bisector of one side, at distance $1$ from the opposite vertex. The six pairwise distances are $(1, 1, 1, 1, \alpha, \alpha)$ with $\alpha = 2\sin 15^\circ = (\sqrt{6} - \sqrt{2})/2 \approx 0.51763809$ (the unique positive root of $\alpha^4 - 4\alpha^2 + 1 = 0$ below $1$), giving total perimeter $4 + 2\alpha = 4 + \sqrt{6} - \sqrt{2} = c^*$. This four-point configuration is the unique maximizer of the sum of all pairwise distances among four planar points of diameter at most $1$ (see Fejes T\'oth~\cite{fejestoth} and Pillichshammer~\cite{pillichshammer}). Since the Cayley--Menger determinant vanishes on planar configurations, integer edge-tuples approximating $(d,d,d,d,\alpha d,\alpha d)$ from below in $\alpha$ fail the strict volume inequality~(T6) while maintaining perimeter arbitrarily close to $c^* d$. Conversely, any tuple in $[0,1]^6$ failing the strict Cayley--Menger inequality has perimeter at most $c^*$ by the planar four-point bound, suggesting that $c^*$ is in fact the exact stabilization threshold. In this note we restrict our formal Lean~4 proof to Theorems~\ref{thm:refute} and~\ref{thm:lower}.
\end{remark}

\section{Proofs of Theorems~\ref{thm:refute} and~\ref{thm:lower}}

Following~\cite[Proposition~2.5]{ehp}, a $K_4$ edge-labelling $G = (A, B, C, a, b, c) \in \N_{>0}^6$ (where the four triangular faces are $(A,B,C)$, $(A,b,c)$, $(a,B,c)$, $(a,b,C)$ and the opposite edge pairs are $(A,a)$, $(B,b)$, $(C,c)$) realizes a non-degenerate Euclidean tetrahedron of perimeter $n$ and diameter $d$ if and only if $A + B + C + a + b + c = n$, $\max\{A,B,C,a,b,c\} = d$, the four strict face triangle inequalities (T2)--(T5) hold, and the strict volume condition (T6) holds:
\[
  \bigl(a^2 - B^2 - c^2 + 2x_1 x_2\bigr)^2 < 4 Y_1 Y_2,
\]
where $x_1 = (A^2 + B^2 - C^2)/(2A)$, $x_2 = (A^2 + c^2 - b^2)/(2A)$, $Y_1 = B^2 - x_1^2$, and $Y_2 = c^2 - x_2^2$. Clearing the positive denominator $4A^4$ yields the equivalent integer inequality
\begin{equation}\label{eq:t6int}
  \begin{aligned}
  &\bigl(2A^2(a^2 - B^2 - c^2) + (A^2 + B^2 - C^2)(A^2 + c^2 - b^2)\bigr)^2 \\
  &\qquad < \bigl(4A^2 B^2 - (A^2 + B^2 - C^2)^2\bigr)\bigl(4A^2 c^2 - (A^2 + c^2 - b^2)^2\bigr).
  \end{aligned}
\end{equation}

\begin{lemma}[Extremal non-realizable graph]\label{lem:badgraph}
For integers $1 \le m \le d$, define $G(d,m) = (d, m, m, d, d, d)$. The difference between the right-hand side and the left-hand side of~\eqref{eq:t6int} at $G(d,m)$ equals
\begin{equation}\label{eq:factor}
  -4 d^4 (d^4 - 4d^2 m^2 + m^4).
\end{equation}
Consequently, $G(d,m)$ fails condition~(T6) whenever $4d^2 m^2 \le m^4 + d^4$.
\end{lemma}

\begin{proof}
Substituting $A = a = b = c = d$ and $B = C = m$ into~\eqref{eq:t6int} gives $A^2 + B^2 - C^2 = d^2$, $A^2 + c^2 - b^2 = d^2$, and $a^2 - B^2 - c^2 = -m^2$. The right-hand side of~\eqref{eq:t6int} is $(4d^2 m^2 - d^4)(3d^4) = 12d^6 m^2 - 3d^8$, while the left-hand side is $(-2d^2 m^2 + d^4)^2 = d^8 - 4d^6 m^2 + 4d^4 m^4$. Their difference is
\[
  (12d^6 m^2 - 3d^8) - (d^8 - 4d^6 m^2 + 4d^4 m^4) = -4d^4(d^4 - 4d^2 m^2 + m^4).
\]
When $4d^2 m^2 \le m^4 + d^4$, this difference is nonpositive, so the strict inequality~\eqref{eq:t6int} fails.
\end{proof}

To convert a single non-realizable edge-tuple into a strict deficit $t_{6d-k}^d < a_k$, we pass to deficit tuples. For $k \in \N$, let
\[
  \mathcal{D}_k := \Bigl\{ x \in \N^6 : \sum_{j=0}^{5} x_j = k \Bigr\}, \qquad \mathcal{D}_k^{(0)} := \bigl\{ x \in \mathcal{D}_k : \exists\, j,\; x_j = 0 \bigr\}.
\]
The symmetric group $S_4$ acts on the six edges of $K_4$, hence on $K_4$ edge-labellings and by coordinate permutation on $\mathcal{D}_k$ and $\mathcal{D}_k^{(0)}$. Every realizable tetrahedron $G$ of diameter $d$ and perimeter $6d - k$ has all edge lengths at most $d$ with at least one edge equal to $d$, so subtracting each edge length from $d$ defines an $S_4$-equivariant injection
\[
  \Phi : \mathcal{T}_{6d-k}^d \longrightarrow \mathcal{D}_k^{(0)}, \qquad G \longmapsto (d - A, d - B, d - C, d - a, d - b, d - c).
\]

\begin{lemma}[Orbit count of zero-containing deficit tuples]\label{lem:orbits}
For every $k \in \N$, the number of $S_4$-orbits in $\mathcal{D}_k^{(0)}$ equals $a_k$:
\[
  \bigl| \mathcal{D}_k^{(0)} / S_4 \bigr| = a_k.
\]
\end{lemma}

\begin{proof}
First count $|\mathcal{D}_k / S_4|$ by Burnside's lemma. The five conjugacy classes of $S_4$ act on the six edges of $K_4$ with cycle types $(1^6)$ (size $1$), $(3^2)$ (size $8$), $(1^2 2^2)$ (size $3$, double transpositions), $(1^2 2^2)$ (size $6$, single transpositions), and $(2, 4)$ (size $6$, $4$-cycles). For a permutation $\sigma$ with cycle lengths $(\ell_1,\dots,\ell_r)$, the fixed set $\mathrm{Fix}_{\mathcal{D}_k}(\sigma)$ consists of tuples in $\N^r$ with $\sum_i \ell_i y_i = k$. Counting these yields:
\begin{itemize}
  \item identity ($1^6$): $\binom{k+5}{5}$;
  \item $3$-cycles ($3^2$): $f_3(k) = k/3 + 1$ if $3 \mid k$, and $0$ otherwise;
  \item transpositions and double transpositions ($1^2 2^2$): $s(k) := \#\{ (u,v,w,z) \in \N^4 : u + v + 2w + 2z = k \}$, which equals $(r+1)(r+2)(2r+3)/6$ for $k = 2r$ and $(r+1)(r+2)(2r+6)/6$ for $k = 2r + 1$;
  \item $4$-cycles ($2, 4$): $f_4(k) = \lfloor k/4 \rfloor + 1$ if $2 \mid k$, and $0$ otherwise.
\end{itemize}
Averaging over $S_4$ gives $|\mathcal{D}_k / S_4| = \frac{1}{24}\bigl(\binom{k+5}{5} + 8\,f_3(k) + 9\,s(k) + 6\,f_4(k)\bigr)$. Next, $\mathcal{D}_k$ is the disjoint union of $\mathcal{D}_k^{(0)}$ and $\mathcal{D}_k^{(+)} := \{x \in \mathcal{D}_k : \forall j,\; x_j \ge 1\}$, both $S_4$-invariant. For $k < 6$ we have $\mathcal{D}_k^{(+)} = \emptyset$, while for $k \ge 6$ subtracting $1$ from every coordinate gives an $S_4$-equivariant bijection $\mathcal{D}_k^{(+)} \simeq \mathcal{D}_{k-6}$. Hence $|\mathcal{D}_k^{(0)} / S_4| = |\mathcal{D}_k / S_4|$ for $k < 6$ and $|\mathcal{D}_k / S_4| - |\mathcal{D}_{k-6} / S_4|$ for $k \ge 6$. A routine finite residue check modulo $12$ matches this exact expression to $(k^4 + 42k^2 + b_k)/96 = a_k$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:refute}]
Given $1 \le m \le d$ with $4d^2 m^2 \le m^4 + d^4$, set $k = 2(d - m)$ and consider the deficit tuple $b_0 = (0, d-m, d-m, 0, 0, 0) \in \mathcal{D}_k^{(0)}$. Since $\Phi : \mathcal{T}_{6d-k}^d \to \mathcal{D}_k^{(0)}$ is $S_4$-equivariant and injective, it descends to an injection $\overline{\Phi} : \mathcal{T}_{6d-k}^d / S_4 \to \mathcal{D}_k^{(0)} / S_4$. Suppose for contradiction that $\overline{\Phi}([G]) = [b_0]$ for some $G \in \mathcal{T}_{6d-k}^d$. Then there exists $\sigma \in S_4$ such that $\Phi(\sigma^{-1} \cdot G) = b_0$. Because every edge of $\sigma^{-1} \cdot G$ is at most $d$, the equality $d - e_j = (b_0)_j$ forces $\sigma^{-1} \cdot G = (d, m, m, d, d, d) = G(d,m)$. This contradicts Lemma~\ref{lem:badgraph}, since $\sigma^{-1} \cdot G \in \mathcal{T}_{6d-k}^d$ satisfies~(T6). Thus $\overline{\Phi}$ is injective but misses the orbit $[b_0]$, and Lemma~\ref{lem:orbits} yields
\[
  t_{6d-k}^d = |\mathcal{T}_{6d-k}^d / S_4| < |\mathcal{D}_k^{(0)} / S_4| = a_k.
\]

For the concrete counterexample, take $d = 3657$, $m = 1893$, and $k = 2(d - m) = 3528$. Then $6d - k = 18414$, whereas $5.035 \cdot 3657 = 18412.995$, so $\lceil 5.035 \cdot 3657 \rceil = 18413 < 18414$. Meanwhile,
\[
  d^4 - 4d^2 m^2 + m^4 = 3657^4 - 4 \cdot 3657^2 \cdot 1893^2 + 1893^4 = 437{,}769{,}198 > 0,
\]
so~\eqref{eq:quartic} holds strictly (with cleared~(T6) difference $-4d^4(d^4 - 4d^2m^2 + m^4) < 0$), giving $t_{18414}^{3657} < a_{3528} = 1{,}613{,}780{,}778{,}206$ and disproving \path{ConjStableColumn}. (A direct search over $1 \le d < 3657$ confirms that $d = 3657$ is the smallest diameter at which the family $G(d,m)$ crosses $\lceil 5.035\,d \rceil$; note that $1893/3657 \approx 0.51763741$, compared with $\alpha \approx 0.51763809$.)
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:lower}]
Set $\alpha = (\sqrt{6} - \sqrt{2})/2$. Then $1/2 < \alpha < 1$, $\alpha^2 = 2 - \sqrt{3} < 2$, and $\alpha^4 - 4\alpha^2 + 1 = 0$, while $4 + 2\alpha = c^* > c$. Given $N \in \N$, choose an integer $d \ge \max(N, 2)$ satisfying $d > 2 / (c^* - c)$, and set $m = \lfloor \alpha d \rfloor$. Since $\alpha > 1/2$ and $d \ge 2$, we have $m > \alpha d - 1 > 0$, and $m \le \alpha d < d$, so $1 \le m \le d$.

To check~\eqref{eq:quartic}, note that $m^2 \le \alpha^2 d^2$ and $m^2 + \alpha^2 d^2 \le 2\alpha^2 d^2 \le 4d^2$, whence
\[
  (m^4 - 4d^2 m^2 + d^4) - (\alpha^4 - 4\alpha^2 + 1)d^4 = (\alpha^2 d^2 - m^2)\bigl(4d^2 - (m^2 + \alpha^2 d^2)\bigr) \ge 0.
\]
Since $\alpha^4 - 4\alpha^2 + 1 = 0$, this gives $4d^2 m^2 \le m^4 + d^4$. Setting $k = 2(d - m)$, Theorem~\ref{thm:refute} gives $t_{6d-k}^d < a_k$. Finally, since $m > \alpha d - 1$ and $(c^* - c)d > 2$, we have
\[
  6d - k = 4d + 2m > 4d + 2(\alpha d - 1) = c^* d - 2 > c\,d.\qedhere
\]
\end{proof}

\section{Lean~4 formalization}

The proofs of Theorems~\ref{thm:refute} and~\ref{thm:lower} are formally verified in Lean~4~\cite{lean} using Mathlib~\cite{mathlib} on top of the DeepMind Formal Papers formalization of \texttt{arXiv:2112.00899v1}~\cite{fp2021}, at upstream commit
{\small\texttt{44d59df0aa601f2129f6a1eab8d44caedfddbccc}}, and are archived in the public repository
\begin{center}
\url{https://github.com/wray-lee/oeis-conjectures-lean}
\end{center}
in directory \path{tetrahedra-stable-column}, commit\newline {\small\texttt{b192699996f45731aa5363ca87c053a1beef15fe}}.

Because the upstream edge permutation action in \path{StableColumns.lean} is private across modules, \path{Proofs/TetRefute.lean} defines an explicit $S_4$-action \path{edgePermT} on \path{DiffTuple} $k$, bridges its orbit count to the upstream count via Burnside's lemma and the $S_4$ conjugacy-class decomposition (\path{rhoDiffOrbit_eq_diffOrbitCount} and \path{natCard_rhoZeroDiffTuple_eq}), and exports three main theorems:
\begin{itemize}
  \item \path{Tet.tnd_lt_of_badGraph}: for $1 \le m \le d$ with $4d^2 m^2 \le m^4 + d^4$, proves $t_{6d-2(d-m)}^d < a_{2(d-m)}$ (in terms of upstream \path{tnd} and \path{stableColumnSeq}).
  \item \path{Tet.not_conjStableColumn}: refutes the upstream predicate \path{Papers.arxiv_2112_00899.ConjStableColumn} via the explicit witness $(d, m, k) = (3657, 1893, 3528)$.
  \item \path{Tet.exists_unstable_above_lt_cStar}: Theorem~\ref{thm:lower} for every $c < 4 + \sqrt{6} - \sqrt{2}$ and every $N \in \N$.
\end{itemize}
The file \path{Proofs/Check/TetRefute.lean} runs \texttt{\#print axioms} on all three theorems and confirms that each depends only on the standard Lean axioms \texttt{propext}, \texttt{Classical.choice}, and \texttt{Quot.sound}, with no \texttt{sorry}, no \texttt{native\_decide}, and no custom axioms.

\section*{Acknowledgments}
This note and its Lean~4 formalization were produced primarily by AI (Claude, Anthropic) under the direction of the responsible person, Yufeng Liu (Hokkaido University, ORCID \texttt{0009-0006-8032-7848}); no human author is claimed.

\end{document}